\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={Prescribed Columns and Sparse Completion for Random Matroid Bases}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Prescribed columns for random bases]{Prescribed Columns and Sparse Completion for Random Matroid Bases}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
Can we order a list of bases as the rows of a square so that reading
down the columns recovers the same list of bases? We prove that this
holds with high probability for independent samples from a common law
satisfying submodular dominance, provided all inclusion probabilities
are bounded away from zero. The result allows an arbitrary sparse
partial filling. By allowing dependence between rows we can guarantee
completion while preserving the exact law of each row.
On every finite matroid one can choose a sampling law
with any feasible marginals satisfying this bound. Examples include
uniform spanning trees on bounded-degree graphs. On the complete
graph, at least \(16.88\%\) of the entries miss their prescribed
columns with high probability, even after reordering the columns.
\end{abstract}
\maketitle

\section{Prescribing the output bases}

Suppose \(B_1,\ldots,B_n\) are bases of a matroid of rank \(n\).
Rota's basis conjecture asks for an arrangement with these bases as
rows and a basis in each column. We ask for column \(j\) to contain
exactly \(B_j\). Even two elements occurring only in row \(i\) make
this impossible. Both need the cell \((i,i)\).

There is a second obstacle. If two elements are parallel, no input
basis contains both. More generally, short circuits can prevent whole
groups of elements from occurring together. We show that a condition
on the sampling law lets us divide the elements into a bounded number
of classes within which all small groups occur often. The key estimate
bounds the loss in a joint inclusion probability by the sum of the
losses for pairs.

Let \(B\) be a random \(n\)-element subset of a finite set \(E\).
Write \(p_e=\Pr(e\in B)\) and let \(R\) include the elements
independently with probabilities \(p_e\). Following Qiu and
Singla~\cite{QS}, we say the law satisfies \emph{submodular dominance}
if
\[
 \mathbb E f(B)\ge \mathbb E f(R)
\]
for every submodular function \(f\) on \(2^E\), that is, every \(f\)
satisfying \(f(S)+f(T)\ge f(S\cup T)+f(S\cap T)\).
For supermodular functions the inequality reverses.

For given samples, a partial filling is \emph{legal} if each filled
cell \((i,j)\) contains an element of \(B_i\cap B_j\), with no
repetition in a row or a column. Its \emph{load} is the largest
number of filled cells in a row, in a column, or carrying a single
element.

\begin{theorem}\label{th:general}
For every \(\alpha>0\) there is a constant \(\delta>0\) with the
following property. Let \(B_1,\ldots,B_n\) be independent copies of
\(B\), whose law satisfies submodular dominance and \(p_e\ge\alpha\)
for all \(e\in E\). With probability \(1-o(1)\), every legal partial
filling of load at most \(\delta n\) extends to an array satisfying
\[
 \{b_{ij}:1\le j\le n\}=B_i,\qquad
 \{b_{ij}:1\le i\le n\}=B_j .
\]
The error is uniform over all such laws.
\end{theorem}

The filling may be chosen after seeing all the samples. In particular
the empty filling is allowed. Each occurrence is used precisely once,
with its row recording its origin.

\begin{corollary}\label{cor:matroid}
Let \(p\) be a point of the base polytope of a rank-\(n\) matroid,
with \(p_e\ge\alpha>0\) for every element. There is a law on its bases
with marginals \(p\) to which Theorem~\ref{th:general} applies.
Such a law with \(\alpha=1/k\) exists whenever the ground set can
be covered by \(k\) independent sets.
\end{corollary}

\begin{proof}
Start with a convex combination of basis vectors with mean \(p\)
and apply swap rounding~\cite{CVZ}. Here are the details that give
dominance simultaneously for all submodular functions. To merge
distinct bases \(A,C\) of positive weights \(a,c\), take
\(u\in A\setminus C\). Symmetric basis exchange gives
\(v\in C\setminus A\) such that both exchanges give bases.
Replace \(A\) by \(A-u+v\) with probability \(c/(a+c)\), and
otherwise replace \(C\) by \(C-v+u\). This reduces the difference
between them. Once equal, combine their weights and continue.
The mean vector is a martingale whose steps are along coordinate
differences. The multilinear extension of a submodular function is
convex on each such line, since its mixed second derivatives are
nonpositive and its pure second derivatives vanish. Its expected
value therefore never decreases. At termination we have a single
basis with the required marginals and dominance. For the last claim,
extend each of the \(k\) sets to a basis and average their indicators.
\end{proof}

The choice of law matters. For instance, choose one of two disjoint
bases with equal probability. Every marginal is \(1/2\), yet two
different samples leave their common cell empty.

\begin{corollary}\label{th:volume}
Let \(A\) be a real matrix of row rank \(n\) with \(n\) rows.
Theorem~\ref{th:general} applies to the volume law
\(\Pr(B=T)=\det(A_T)^2/\det(AA^{\mathsf T})\) on sets of \(n\)
column indices whenever the marginal bound holds.
\end{corollary}

\begin{proof}
The law is the projection determinantal measure associated with
\(A^{\mathsf T}(AA^{\mathsf T})^{-1}A\), by taking principal minors
of order \(n\). Such measures are negatively associated
\cite[Theorem~6.5]{Lyons}. Negative association implies submodular
dominance~\cite{QS}. Indeed, make one coordinate at a time independent
of the others, retaining its marginal. The gain in a submodular
function from adding that element decreases as the other set grows.
Its covariance with the coordinate is therefore nonnegative.
Making the coordinate independent can only decrease the expectation,
and negative association persists under this operation.
\end{proof}

\begin{corollary}\label{cor:trees}
Let \(G\) be a connected loopless graph on \(n+1\) vertices. Suppose
each edge has at least one endpoint of degree at most a fixed \(D\).
With probability \(1-o(1)\), \(n\) independent uniform spanning trees
\(T_1,\ldots,T_n\) of \(G\) can be arranged with row \(i\) and column
\(i\) both having edge set \(T_i\). The same sparse completion conclusion holds.
\end{corollary}

\begin{proof}
Take an oriented incidence matrix and delete one row. The maximal minors
are zero except on spanning trees, where leaf elimination gives absolute
determinant one. For an edge \(e\) at a vertex \(v\) of degree at most
\(D\), map each tree omitting \(e\) to a tree containing it. Add \(e\)
and remove the other edge of the resulting cycle at \(v\). Each image
has at most \(D-1\) preimages, since the removed edge determines the
original tree. Thus \(p_e\ge 1/D\), and Corollary~\ref{th:volume} applies.
\end{proof}

This includes graphs of bounded maximum degree, as well as the graph
obtained by subdividing every edge of an arbitrary connected simple
graph once. In the latter example the old vertices may have unbounded
degree.

Sauermann~\cite{Sauermann} studied uniform random vector-space bases
over a fixed finite field and asked about random trees in Problem~7.1.
K\"uhn~\cite[Theorems~1.3 and 3.3]{Kuhn} resolved the complete-graph
problem and gave a deterministic criterion for pseudorandom rooted tree
systems. The freedom to change the output trees matters on that host.

In Section~\ref{sec:miss} we quantify the obstruction on the complete
graph. First we prove the positive result, using only the incidences
of the sampled sets.

\subsection*{The incidence graph}
Make two copies \(I,J\) of \([n]=\{1,\ldots,n\}\), for the rows and
columns. Join all pairs in \(I\times J\). Join \(e\in E\) to \(i\in I\)
if \(e\in B_i\), and to \(j\in J\) if \(e\in B_j\).
A triangle \((i,j,e)\) places \(e\) in cell \((i,j)\).
A triangle decomposition, meaning a partition of the edges into
triangles, gives precisely the desired array.

There are two obstacles to applying a design theorem immediately.
Corresponding row and column vertices have \emph{identical} neighbours
in \(E\). Also, if the ground set contains a short circuit, no row
contains all its elements. For trees on a square grid the four edges
of any square already give this obstruction to a common neighbourhood.
We treat the diagonal cells separately in the fractional weights and
split \(E\) into classes that separate all small circuits. This leaves
a balancing problem, since the number of elements of a class can vary
from row to row.

\section{A triangle decomposition criterion}

We give the precise version of the design theorem needed below.
In a tripartite graph a vertex is \emph{balanced} if its degrees into
the other two parts are equal.

\begin{lemma}\label{lem:design}
There is an absolute integer \(K\) with the following property.
Suppose a sequence of simple tripartite graphs has parts of size
\(\Theta(n)\), and all vertices are balanced. Suppose further that
\begin{enumerate}
\item in any part, any set of at most \(K\) vertices outside that
part has at least \(\gamma n\) common neighbours in the part,
for a fixed \(\gamma>0\),
\item the triangles can be given weights in \([c/n,C/n]\) for fixed
\(0<c<C\), so the sum at each edge is \(1+o(1)\), uniformly.
\end{enumerate}
For all sufficiently large \(n\) the graph has a triangle decomposition.
\end{lemma}

\begin{proof}
Apply Keevash~\cite[Theorem~5.13]{Keevash} to the triangle with one
edge colour, \(q=3,r=2,D=1\). Take \(K=3h\), where \(h\) is the
constant there. Write \(N\) for the total number of vertices.
The ambient labelled complex consists of all injections from subsets
of \([3]\) respecting the three parts. It is exactly adapted to the
identity group in the sense of \cite[Definition~5.12]{Keevash}.
Every supported triangle has just one part-respecting labelling.

For extendability, an extension of rank \(h\) uses at most \(h\)
vertices of each part. Given the fixed vertices of the extension, place
the new vertices one by one. For each one, the required edges to
previously placed vertices restrict the choices to a common neighbourhood
as in (1). Edges with both ends fixed are excluded from the new
requirements by \cite[Definition~4.5]{Keevash}. Avoiding the vertices
already used leaves at least \(\gamma n-3h\) choices. With \(v\le 3h\)
new vertices this gives at least \(\omega N^v\) extensions for a
sufficiently small fixed \(\omega>0\), both for the graph and for
the ambient complex. Decrease \(\omega\) further to meet the upper
bound in the theorem and to put all weights in
\([\omega/N,\omega^{-1}/N]\). The error in (2) is eventually smaller
than the fixed regularity tolerance of that theorem.

It remains to give an integral decomposition in the ambient complex,
where coefficients may have either sign. Denote the three edge
matrices by \(U_{ij},V_{ie},W_{je}\), indexed in the order of the
three parts. Fix \(e_0\) in the third part. For each \(e\ne e_0\)
choose an integer matrix \(L_e\) with row sums \(V_{ie}\) and column
sums \(W_{je}\). Balance at \(e\) gives equal totals, so one may
pair the two lists of neighbours. Put \(L_{e_0}=U-\sum_{e\ne e_0}L_e\).
Balance in the first two parts gives the required margins for \(L_{e_0}\).
The coefficient of \((i,j,e)\) is \((L_e)_{ij}\). This verifies the
lattice condition of \cite[Definition~5.1]{Keevash}, including zero
total multiplicity on every absent edge. The theorem now gives a
decomposition using only edges of the graph.
\end{proof}

\section{Dividing the cells among the classes}

Here and below all error estimates in an indexed family are uniform.
We use Hoeffding's inequality, including the comparison with sampling
without replacement~\cite[Section~6]{Hoeffding}. In particular,
a sum of at most \(n\) independent indicator variables, or a
hypergeometric count with sample size at most \(n\), differs from
its mean by at most \(n^{3/4}\) except with probability
\(2\exp(-2\sqrt n)\) or less.

\begin{lemma}\label{lem:classes}
Let \(B_1,\ldots,B_n\) be \(n\)-sets in \(E\), with \(|E|=O(n)\).
Partition \(E\) into a fixed number \(d\) of classes \(E_a\).
Give each \(e\) a number \(p_e\in[\alpha,1]\), for fixed \(\alpha>0\),
and write
\[
 I_e=\{i:e\in B_i\},\qquad
 \rho_a=\frac1n\sum_{e\in E_a}p_e .
\]
Assume \(\sum_a\rho_a=1\) and \(\rho_a\ge\lambda>0\). Suppose
\begin{align}
 |I_e|&=np_e+o(n),&
 |B_i\cap E_a|&=n\rho_a+o(n),\label{eq:margins}\\
 \sum_{e\in B_i\cap B_j\cap E_a}p_e^{-1}
 &=n\rho_a+o(n)\qquad(i\ne j).\label{eq:pairs}
\end{align}
For some fixed \(\tau>0\), assume that any at most \(K\) of the
\(B_i\) have at least \(\tau n\) elements in common in each \(E_a\),
and any at most \(K\) elements of one \(E_a\) occur together in at least
\(\tau n\) of the \(B_i\). Here \(K\) is from Lemma~\ref{lem:design}.
Then every legal partial filling of load \(o(n)\) extends to
the prescribed array for all sufficiently large \(n\).
\end{lemma}

\begin{proof}
Delete the filled cells and their two membership edges from the
incidence graph. Write \(I_e^r,I_e^c\) for the remaining row and
column neighbours of \(e\). Both differ from \(I_e\) in \(o(n)\)
places. Put \(m^r_{ia},m^c_{ja}\) equal to the remaining numbers of
elements of class \(a\) needed by row \(i\) and column \(j\).
Both are \(n\rho_a+o(n)\). Their totals over the respective lines
agree, since a filled cell removes one demand on each side.

\medskip
\noindent\textit{Initial assignment.}
In row \(i\), place \(m^r_{ia}\) copies of each symbol \(a\) into
the vacant cells in a uniformly random order, independently between
rows. The following properties hold simultaneously with probability
\(1-o(1)\).
\begin{enumerate}
\item Each column \(j\) contains \(m^c_{ja}+o(n)\) copies of each
symbol \(a\). For distinct columns \(j,j'\) and distinct \(a,b\),
at least \(\beta n\) rows have the ordered pair \(a,b\) in these
two vacant positions, for some constant \(\beta>0\).
\item For each \(e\in E_a\), each row contains
\(n\rho_a p_e+o(n)\) cells labelled \(a\) in columns of \(I_e^c\).
The same holds for each column with row indices in \(I_e^r\).
\item For each \(a\) take the row--column edges labelled \(a\) and
the remaining membership edges at \(E_a\). In this graph every set
of at most \(K\) vertices outside one part has at least \(\gamma n\)
common neighbours in that part, for some fixed \(\gamma>0\).
\end{enumerate}
For (1), all but \(o(n)\) rows are available at both columns.
Each such row has probability \(\rho_a\rho_b+o(1)\) of giving the
pair. The single-column probabilities at vacant cells are
\(\rho_a+o(1)\). For (2) the count is hypergeometric in a row and
a sum of independent indicators in a column, with the stated mean
up to \(o(n)\) by \eqref{eq:margins}.

For (3), common neighbours in \(E_a\) are supplied by hypothesis,
with at most \(Ko(n)\) losses. For common neighbours in \(I\),
start with the rows containing all specified elements and discard
those unavailable at a specified column or missing a required
membership edge. At least \(\tau n-o(n)\) remain. For \(u\le K\)
specified columns each such row qualifies independently with
probability at least \((\lambda/2)^u\) for large \(n\). For common
neighbours in \(J\), start with the corresponding columns and
intersect successively with the positions of \(a\) in each specified
row. Each step retains a fraction at least \(\lambda/2\) except with
probability \(\exp(-\Omega(n))\), by hypergeometric concentration.
There are only polynomially many tests.

\medskip
\noindent\textit{Correcting column counts.}
Fix such a table and a buffer symbol \(a_0\). If there is only
one symbol the counts are already exact. Otherwise, whenever
\(a\ne a_0\) is in surplus at \(j\), it is in deficit at some \(k\).
Choose a row with \(a,a_0\) in two originally vacant cells at
\(j,k\), and exchange them. The sum of absolute discrepancies for
nonbuffer symbols drops by two. At the end the buffer counts are
forced by the column sizes.

To see that a row is always available, bound the initial nonbuffer
discrepancy sum in each column by \(\xi n\), where \(\xi=o(1)\)
and \(\xi\ge n^{-1/2}\). Each column changes at most \(\xi n\)
times. Exclude rows already touched at least \(\sqrt{\xi}\,n\)
times. There are at most \(\sqrt{\xi}\,n\) such rows since the
total number of touches is at most \(\xi n^2\).
At least \(\beta n-2\xi n-\sqrt{\xi}\,n>0\) choices remain.
Every row thus receives at most \(\sqrt{\xi}\,n+2\) touches.
Properties (2) and (3) persist with errors \(o(n)\) and a possibly
smaller \(\gamma\).

\medskip
\noindent\textit{Decomposing each class.}
The graph in (3) is now balanced at every vertex. For a triangle
\((i,j,e)\) in the graph of class \(a\) put
\[
 w(i,j,e)=
 \begin{cases}
  (n\rho_a p_e)^{-1}& i\ne j,\\
  |B_i\cap E_a|^{-1}& i=j .
 \end{cases}
\]
These weights are uniformly of order \(1/n\).
The diagonal row--column edges have load \(1+o(1)\), since only
\(o(n)\) membership edges per line were removed. The others
have the same load by \eqref{eq:pairs} and \(p_e\ge\alpha\). For an edge between a
row or column and an element \(e\), property (2) gives
\(n\rho_a p_e+o(n)\) triangles, at most one of which is diagonal.
Its load is also \(1+o(1)\).
Lemma~\ref{lem:design} gives a triangle decomposition in each class.
The classes partition the remaining cells and membership edges.
Restore the original entries to obtain the required array.
\end{proof}

\section{From pair correlations to common neighbourhoods}

Let \(X_e\) denote the indicator of \(e\in B\). For \(e\ne f\), put
\[
 d_{ef}=p_ep_f-\mathbb E(X_eX_f).
\]
The following observation explains why we can control short circuits
without using a representation of the matroid.

\begin{lemma}\label{lem:loss}
Under submodular dominance, for every \(F\subseteq E\),
\[
 0\le \prod_{e\in F}p_e-\Pr(F\subseteq B)
 \le \sum_{\{e,f\}\subseteq F}d_{ef}.
\]
In particular \(d_{ef}\ge0\). If \(|B|=n\) almost surely, then
\(\sum_{f\ne e}d_{ef}=p_e(1-p_e)\le1/4\).
\end{lemma}
\begin{proof}
The indicator of containing \(F\) is supermodular. Subtracting the
number of pairs present from \(F\) makes it submodular. Indeed,
the mixed difference in two coordinates of \(F\) is now either
\(-1\) or zero, and all other mixed differences vanish. Comparing
each function with its expectation under independent sampling gives
the two bounds. The identity follows from
\(\sum_{f\ne e} X_eX_f=(n-1)X_e\) and \(\sum_f p_f=n\).
\end{proof}

\begin{lemma}\label{lem:concentration}
For \(0\le w_e\le C\) and \(Z=\sum_{e\in B}w_e\), we have
\[
 \Pr\left(\left|Z-\sum_e p_e w_e\right|>n^{3/4}\right)
 \le 2\exp(-c_C\sqrt n)
\]
for some \(c_C>0\) and all sufficiently large \(n\).
\end{lemma}
\begin{proof}
For either sign of \(t\) the function
\(S\mapsto\exp(t\sum_{e\in S}w_e)\) is supermodular, since
\((\exp(tw_e)-1)(\exp(tw_f)-1)\ge0\).
Independent sampling therefore bounds the exponential moment from
above. For \(|t|\le1\) this gives
\[
 \log\mathbb E\exp(t(Z-\mathbb E Z))
 \le \sum_e p_e(\exp(tw_e)-1-tw_e)\le C'nt^2
\]
with \(C'\ge1\) depending only on \(C\). Apply Markov's inequality
at \(t=\pm n^{-1/4}/(2C')\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:general}]
We can assume \(0<\alpha\le1\). Since \(\sum_e p_e=n\), we have
\(n\le |E|\le n/\alpha\). Take \(K\ge2\) from Lemma~\ref{lem:design}.
Join two elements if \(d_{ef}>\alpha^K/(2K^2)\).
By Lemma~\ref{lem:loss} this graph has maximum degree at most
\(D=\lceil K^2/\alpha^K\rceil\).
Colour it properly with \(d=D+1\) colours. Each class can be made
to have at least \(\epsilon n\) vertices, where
\(\epsilon=1/(10d^2)\). Take a largest class of size at least \(n/d\).
Bring every undersized class up to \(\lceil\epsilon n\rceil\)
by transferring vertices from this donor class. The existing members
of a small class exclude at most \(D\lceil\epsilon n\rceil\)
candidates. Earlier moves consume at most \(d\lceil\epsilon n\rceil\),
and all the transferred vertices are mutually nonadjacent.
Enough vertices remain for every move and for the donor class.

Let \(E_a\) be the resulting classes. We have \(\rho_a\ge\alpha\epsilon\).
For \(F\subseteq E_a\), \(|F|\le K\), Lemma~\ref{lem:loss} gives
\[
 \Pr(F\subseteq B)\ge\alpha^K-\binom K2\frac{\alpha^K}{2K^2}
 \ge\alpha^K/2 .
\]
Thus with high probability each such \(F\) is contained in a positive
fraction of the \(n\) independent samples, simultaneously for all \(F\).
In the other direction, start from any \(E_a\) and intersect successively
with at most \(K\) distinct samples. Conditional on the previous
samples, the expected size at each step is at least \(\alpha\)
times the previous size. Lemma~\ref{lem:concentration} applied to
the indicator of the current set shows that each step retains at
least the fraction \(\alpha/2\) with high probability. At every step
the set still has linear size. All these statements hold simultaneously
by a union bound over at most \(O(n^K)\) choices.

Finally, \(|I_e|\) is binomial and the counts
\(|B_i\cap E_a|\) satisfy Lemma~\ref{lem:concentration}, giving
\eqref{eq:margins} with errors \(O(n^{3/4})\).
For \(i\ne j\), condition on \(B_i\). The weighted sum
in \eqref{eq:pairs} is then a linear statistic of \(B_j\)
with weights bounded by \(1/\alpha\) and conditional expectation
\(|B_i\cap E_a|\). Another application of the lemma gives
\eqref{eq:pairs} uniformly. All failure probabilities tend to zero
with bounds depending only on \(\alpha\) and absolute constants.
The resulting deterministic conditions depend only on the fixed
\(\alpha\), with errors bounded by a constant times \(n^{3/4}\).
They guarantee a uniform positive load fraction. Otherwise we could
choose arbitrarily large counterexamples satisfying these conditions
with loads at most \(n/j\), for successive \(j\to\infty\).
This sequence contradicts Lemma~\ref{lem:classes}.
\end{proof}

\subsection*{Counting completions}
Even a small positive load fraction yields many arrays. For a fixed
\(\alpha\) there is \(c>0\) such that, with probability \(1-o(1)\),
the number of prescribed arrays is at least \(n^{c n^2}\).
Indeed, on the good event just proved, all pairwise intersections
have size at least \(\tau n\), by the common neighbourhood condition.
Take \(\lfloor\kappa n\rfloor\) disjoint cyclic diagonals, with
\(0<\kappa<\delta\) so small that \(2\kappa+2\kappa/\delta<\tau/2\).
Fill these cells in any order. At most \(2\kappa n\) elements are
already used on the two lines, and at most \(2\kappa n/\delta\)
have reached \(\lfloor\delta n\rfloor\) uses anywhere in the table.
At least \(\tau n/2\) choices remain at each step. Every filling so
constructed extends, and different fillings have disjoint sets of
completions. This gives the claim.

\section{Preserving the distribution of each row}\label{sec:couple}

Conditioning the samples on the conclusion of Theorem~\ref{th:general}
removes all bad arrays, but may bias even the law of a single row.
We show that the bias can be avoided.

\begin{theorem}\label{th:couple}
Under the hypotheses of Theorem~\ref{th:general}, for all sufficiently
large \(n\) there is a joint law \(\nu\) on \(n\) rows with the
original distribution on each row, supported on lists for which
every legal partial filling of load at most \(\delta n\) extends.
For the independent law \(\mu\), there is \(c>0\) depending only on
\(\alpha\) such that, for every event \(A\),
\[
 \nu(A)\le (1+\exp(-c\sqrt n))\mu(A).
\]
\end{theorem}

We first isolate the finite probability argument. The bound below
does not involve the smallest atom of any row law.

\begin{lemma}\label{lem:couple}
Let \(X_1,\ldots,X_m\) be pairwise independent finite-valued variables
under a law \(\mu\), with \(m\ge1\). Suppose a bad event \(H\) satisfies
\(\Pr(H\mid X_i=a)\le\varepsilon\) at every positive atom, and
\(m\varepsilon\le1/10\). There is a law on \(H^c\) preserving the
law of each \(X_i\) and having density at most
\[
 \frac{1+2m\varepsilon}{(1-2m\varepsilon)(1-\varepsilon)}
\]
relative to \(\mu\). On \(H^c\) the density is also bounded
below by \((1-2m\varepsilon)/(1+2m\varepsilon)\).
\end{lemma}
\begin{proof}
Let \(Y\) be the vector of all centred indicators
\(\mathbf{1}_{\{X_i=a\}}-\Pr(X_i=a)\). For a linear functional \(f\)
write \(Z=f(Y)=\sum_i Z_i(X_i)\) by grouping coordinates. All summands
are centred and pairwise independence gives
\(Z_i(X_i)=\mathbb E[Z\mid X_i]\). Consequently
\[
 \mathbb E[\mathbf{1}_H|Z|]
 \le\varepsilon\sum_i\mathbb E|Z_i(X_i)|
 \le m\varepsilon\mathbb E|Z|.
\]
Put \(a_0=2m\varepsilon\). The vectors \(\mathbb E[wY]\) with
\(w=0\) on \(H\) and \(1-a_0\le w\le1+a_0\) on \(H^c\) form a
compact convex set. For our functional, choosing
\(w=\mathbf{1}_{H^c}(1+a_0\operatorname{sgn}Z)\) gives
\[
 \mathbb E[wZ]\ge(a_0-(1+a_0)m\varepsilon)\mathbb E|Z|\ge0.
\]
Separation now puts the origin in the set. Normalize a weight giving
zero by its expectation, which lies between
\((1-a_0)(1-\varepsilon)\) and \(1+a_0\). This gives the assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:couple}]
Fix the value \(B_1=S\) of one row, leaving the others independent.
We show uniformly in \(S\) that the failure probability is at most
\(\exp(-c_1\sqrt n)\). The one point needing care is the choice of
classes. We need \(|S\cap E_a|=n\rho_a+O(n^{3/4})\) even though \(S\)
is already fixed.

Use the same graph of incompatible pairs as in the proof of
Theorem~\ref{th:general}. Take a proper colouring with \(d=D+1\)
colours to divide it into \(d\) independent layers. Assign each vertex
a fresh independent uniform permutation of the \(d\) colours. Process
the layers in order, giving each vertex the first colour in its
permutation that has not been used at an earlier neighbour. This
produces a proper colouring, uniform in colour at each vertex by
symmetry. Two vertices at distance greater than \(2d\) have independent
colours, since their decisions depend on disjoint sets of permutations.
The degree is bounded, so for any one colour the variance of a sum
of vertex indicators weighted in \([0,1]\) is \(O_\alpha(n)\).
Use weights \(p_e\) and \(\mathbf{1}_{\{e\in S\}}\) in turn.
Both sums have mean \(n/d\). By Chebyshev's inequality we can fix
a colouring with both sums within \(n^{3/4}\) of their means for
every colour.

With this fixed partition the remaining estimates are uniform.
For intersections involving \(S\), start with \(S\cap E_a\) and
expose the other rows. For weighted pair sums involving \(S\),
condition on \(S\) first. Counts of rows containing specified elements
lose at most one trial. Each random test on the samples now fails
with probability at most \(O(\exp(-c_2\sqrt n))\), and there are
polynomially many tests. The subsequent choice of the cell classes
is an existence argument for each list that passes. As before the
deterministic conditions give a uniform positive load fraction,
decreasing \(\delta\) if needed. This proves the claimed conditional
bound. The same reasoning works at every row. Apply
Lemma~\ref{lem:couple} with \(m=n\) and absorb the polynomial factor
into the exponential.
\end{proof}

Exact preservation of even one pair of rows can fail. For the matrix
\([I_n\ I_n]\), volume sampling chooses independently one of the two
copies of each coordinate vector. Two independent bases are disjoint
as sets of column indices with probability \(2^{-n}\). If rows
\(i,j\) have this joint law, cell \((i,j)\) has no admissible entry
on that event.

\section{Sparse samples and the cost of prescribing columns}\label{sec:miss}

Suppose \(B_1,\ldots,B_n\) are independent copies of an \(n\)-set \(B\).
We call a cell a miss if its entry lies outside the set prescribed for
its column. Allow all permutations of the prescribed list. After
permuting the physical columns back, we may always call the column
requesting \(B_i\) column \(i\).

\begin{proposition}\label{prop:single}
Suppose \(\max_e p_e\le A/n\) for a fixed \(A\), and
\(\Pr(F\subseteq B)\le\prod_{e\in F}p_e\) for every \(F\).
Put
\[
 b_n=\frac1n\sum_e p_e(1-p_e)^{n-1},\qquad
 \lambda_n=\sum_e p_e^2(1-p_e)^{n-2}.
\]
With probability \(1-o(1)\) the fraction of misses in every
arrangement of the rows is at least
\[
 b_n+\lambda_n-1+\exp(-\lambda_n)-o(1).
\]
\end{proposition}

\begin{proof}
An element appearing only once can be placed correctly only on the
diagonal. An element appearing in rows \(i,j\) alone can also use
\((i,j)\) and \((j,i)\). All elements with this same pair of rows
compete for just those two off-diagonal cells.

Write \(Z\) for the number of singletons and \(D_{ij}\) for the
number of elements present precisely in rows \(i,j\).
The number of misses is at least
\[
 W-n,\qquad W=Z+2\sum_{i<j}(D_{ij}-1)_+ .
\]
Changing one row alters the occurrence sets of at most \(2n\)
elements. Removing one such element's old contribution and inserting
its new one changes \(W\) by at most two, since each operation has
size at most two and the two operations have opposite signs.
The martingale of successive conditional expectations has increments
of absolute value at most \(4n\), so \(\operatorname{Var}W\le16n^3\).

We have \(\mathbb E Z=n^2b_n\) and
\(\mathbb E D_{12}=\lambda_n\). We claim
\(\Pr(D_{12}=0)=\exp(-\lambda_n)+o(1)\).
For fixed \(k\ge1\), sum over ordered tuples of \(k\) distinct
elements, writing \(F\) for their underlying set. Put
\(q_F=\Pr(F\subseteq B)\), \(p_F=\prod_{e\in F}p_e\),
and \(r_F=\Pr(F\cap B=\varnothing)\). Then
\[
 \mathbb E(D_{12})_k=\sum_F q_F^2 r_F^{n-2}.
\]
Since \(0\le q_F\le p_F\), we have
\(\sum_F(p_F-q_F)\le n^k-(n)_k=O_k(n^{k-1})\).
Hence replacing \(q_F^2\) by \(p_F^2\) costs \(O_{A,k}(1/n)\),
using \(p_F\le(A/n)^k\).
The first two inclusion--exclusion bounds, applied to the dependent
and independent laws, give
\(r_F=\prod_{e\in F}(1-p_e)+O_{A,k}(n^{-2})\).
Raising these quantities to power \(n-2\) costs \(O_{A,k}(1/n)\)
in the sum because \(\sum_F p_F^2\le(\sum_e p_e^2)^k\le A^k\).
Finally the contribution of tuples with repetitions is
\(O_{A,k}(n^{-2})\), by fixing a repeated pair and using
\(\sum_e p_e^4\le (A/n)^2\sum_e p_e^2\).
Thus \(\mathbb E(D_{12})_k=\lambda_n^k+o(1)\).
Use the even and odd inclusion--exclusion truncations for
\(\Pr(D_{12}=0)\), then let the truncation order grow. The exponential
series converges uniformly for \(0\le\lambda_n\le A\), proving the claim.

Now \(\mathbb E(D_{12}-1)_+=\lambda_n-1+\Pr(D_{12}=0)\).
Substitution in \(\mathbb E W\) and Chebyshev's inequality give the result.
\end{proof}

For uniform spanning trees of \(K_{n+1}\), symmetry gives
\(p_e=2/(n+1)\), and the inclusion bound follows from
Lemma~\ref{lem:loss}. Thus \(b_n\to e^{-2}\) and
\(\lambda_n\to 2e^{-2}\). The lower bound on the fraction of misses
is
\[
 3e^{-2}-1+\exp(-2e^{-2})-o(1)=0.1688736\ldots-o(1).
\]
Counting only singletons gives \(e^{-2}-o(1)\). The extra term
measures competition between elements with the same two possible rows.
It remains open here how close the minimum fraction comes to this bound.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}